\documentclass[11pt,a4paper]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=28mm,top=25mm,bottom=26mm]{geometry}
\usepackage{xcolor,needspace,booktabs}
\definecolor{ink}{HTML}{194560}
\usepackage[unicode,colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdftitle={Typical multiplicities in short multiplication tables},
pdfauthor={Brice Pouly}]{hyperref}
\allowdisplaybreaks[1]
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}
\newcommand{\ind}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\subsect}[1]{\par\Needspace{3.5\baselineskip}\medskip\noindent\textbf{#1.}\enspace}
\newcommand{\arp}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{#1}}}
\newcommand{\cR}{\mathcal R}
\newcommand{\cM}{\mathcal M}
\newcommand{\cJ}{\mathcal J}
\newcommand{\ov}{\overline}
\newcommand{\bn}{\mathbf n}
\makeatletter
\renewcommand*\l@section{\vskip3.1pt\@dottedtocline{1}{0pt}{1.8em}}
\makeatother
\newcommand{\cT}{\mathcal T}
\newcommand{\cQ}{\mathcal Q}
\newcommand{\Pp}{\mathbb P}
\newcommand{\N}{\mathbb N}
\newcommand{\logp}[1]{\left[#1\right]_+}
\newcommand{\bb}{\mathbf b}
\begin{document}
\begin{center}
{\LARGE\bfseries Typical multiplicities in short multiplication tables\par}
\vspace{12pt}
{\large Brice Pouly\par}
\vspace{5pt}
{\small Research and writing with substantial assistance from OpenAI language models.\par}
\end{center}

\begin{abstract}
Choose $h\ge2$ integers independently and uniformly in
$(X,X+X/D]$, with $h$ fixed and $1\le D\le(\log X)^C$.
Write $m$ for their product and $r(m)$ for its number of
ordered representations in the same interval. The error in
\[
  \log r(m)=\logp{(\log h)\Omega(m)-(h-1)\log(D\log X)}+E
\]
satisfies $\Pp(|E|>y)\ll\exp(-\delta y)$ for some
$\delta>0$, uniformly for $y\ge0$. Here $[u]_+=\max(u,0)$
and $\Omega$ counts prime factors with multiplicity. The
fixed-proportion case is due to Research Note~54 of
\texttt{bilbillm/math}. We allow the relative length to
tend to zero and give the limiting proportion of products with a
unique representation up to permutation in the transition around
$D=(\log X)^{h\log h/(h-1)-1}$. A different Gaussian distribution
function gives the largest relative size of a subset on which
the contribution of equal products other than permutations to
the $2h$-th moment is negligible.

We prove weighted forms adapted to roots of a fixed polynomial.
At order four they yield a test for a bias of Liouville or
M\"obius on polynomial values. A bias forces sums over products
of primes, with no Liouville or M\"obius coefficients, to
reach the root mean square scale on a positive proportion of
primitive characters. The cancellation needed in this test
remains open.
\end{abstract}
\tableofcontents
\clearpage
\section{A random entry in a multiplication table}\label{sec:entry}

Take the twelve integers from 25 to 36. Among their products
of two factors the only equality between different unordered
pairs is
\[
                        25\cdot36=30\cdot30 .
\]
There are 77 distinct products. If we pick a cell of the
$12$ by $12$ table uniformly, the probability of seeing a
product with more than one unordered representation is $3/144$.
The corresponding probability for a uniformly chosen distinct
product is $1/77$. We study the first sampling rule.

Throughout, $h\ge2$ is a fixed integer, $C>0$ is fixed, and
\begin{equation}\label{eq:range}
 L=\log X,\qquad l=\log L,\qquad
 1\le D\le L^C,\qquad H=X/D,\qquad I=(X,X+H]\cap\N .
\end{equation}
All logarithms are natural. Choose $n_1,\ldots,n_h$ independently
and uniformly in $I$. Put
\[
 m=n_1\cdots n_h,\qquad
 r(m)=\#\{(b_1,\ldots,b_h)\in I^h:b_1\cdots b_h=m\}.
\]
Thus $r(m)$ is the number of ordered representations,
including permutations. Write $U$ for the event that
every representation is a permutation of the chosen tuple.
Let $\Omega$ count prime factors with multiplicity,
$\omega$ count distinct prime factors, and
$[z]_+=\max(z,0)$. Set
\begin{equation}\label{eq:balance}
  F(m)=(\log h)\Omega(m)-(h-1)\log(DL).
\end{equation}

\begin{thm}\label{th:typical}
There is a $\delta>0$ depending only on $h,C$ such that
for every $y\ge0$, uniformly in \eqref{eq:range},
\begin{align}
  \Pp\left(\left|\log r(m)-[F(m)]_+\right|>y\right)
                             &\ll \exp(-\delta y), \label{eq:typical}\\
  \Pp\left(U^c,\ F(m)\le -y\right)
                             &\ll \exp(-\delta y). \label{eq:unique}
\end{align}
\end{thm}

For two factors $F(m)$ is the logarithm of
$2^{\Omega(m)}/(D\log X)$. One can think of assigning each
prime factor to one of the two integers. The logarithm of
the first integer must lie in an interval of length
$\log(1+1/D)$ inside a range of order $\log X$. For $h$
factors there are $h-1$ such restrictions. The theorem
bounds the tails of the logarithmic error uniformly in the
width and detects uniqueness below the transition.

\subsect{Distinct products}
Let $\Phi$ denote the standard normal distribution function.
For later use put
\[
  \nu_{k,h}=kh\log h-(h-1),\qquad
  z_{k,h}=\frac{(h-1)\log D-\nu_{k,h}l}{(\log h)\sqrt{hk l}} .
\]
The case here is $k=1$. The more general parameter counts
irreducible factors in the polynomial application.

\begin{cor}\label{cor:table}
For $I^{(h)}=\{b_1\cdots b_h:b_i\in I\}$,
\[
  \Pp(U)=\Phi(z_{1,h})+o(1),\qquad
  \frac{h!\,|I^{(h)}|}{|I|^h}=\Phi(z_{1,h})+o(1).
\]
If $z_{1,h}\to z\in\R$ then
$\log r(m)/((\log h)\sqrt{hl})$ converges in distribution to
$[G-z]_+$ with $G$ standard normal.
\end{cor}

For example, at $D=L^{2\log 2-1}$ the number of distinct
two-factor products is $(1/4+o(1))|I|^2$. The proportion of
ordered pairs with a unique unordered representation tends to
$1/2$. When $D=1$, the theorem gives
$r(m)=L^{2\log 2-1+o(1)}$ for a typical pair. In this last
case the corollary gives no asymptotic equivalent for
$|I^{(2)}|$, which is of smaller order than $|I|^2$.

\begin{proof}[Deduction of Corollary~\ref{cor:table}]
For a uniform integer in $I$ the variable $(\Omega(n)-l)/\sqrt l$
is asymptotically standard normal. We give a proof including
the weights needed later in Section~\ref{sec:weights}. The
normalized sum over the $h$ inputs has the same limit. Thus
the probability of $|F(m)|\le 2\log l$ is $o(1)$, uniformly
in $D$, by continuity of the limiting distribution. Outside a set of probability $o(1)$, we have
uniqueness below this range and multiplicity tending to
infinity above it. This proves the first assertion and
the law for the logarithm. For the second use
\[
             \frac{|I^{(h)}|}{|I|^h}=\E\frac1{r(m)}.
\]
The probability of repeated inputs is $O_h(1/H)$, so on $U$
we have $r(m)=h!$ apart from this error.
\end{proof}

\subsect{A dense part of the interval}
Given $B\subset I$, its multiplicative energy of order $h$ is
\[
 E_h(B)=\#\{(\bn,\bb)\in B^h\times B^h:
                             n_1\cdots n_h=b_1\cdots b_h\}.
\]
Write $E_h^\circ(B)$ for the same count with permutations
excluded. The two counts differ by
$h!|B|^h+O_h(|B|^{h-1})$. For a Steinhaus random multiplicative
function $f$, obtained by choosing the values at primes
independently and uniformly on the unit circle and extending
completely multiplicatively, we have
$\E|\sum_{n\in B}f(n)|^{2h}=E_h(B)$.

\begin{thm}\label{th:density}
There exist sets $B\subset I$ with $E_h^\circ(B)=o(|I|^h)$ and
\begin{equation}\label{eq:density}
                |B|/|I|=\Phi(z_{1,h}/\sqrt h)+o(1).
\end{equation}
Every sequence of sets with $E_h(B)=O(|I|^h)$ satisfies the
corresponding upper bound for $|B|/|I|$.
More precisely, for each fixed $0<\alpha<1$,
\begin{align}
 \log\left(\min_{\substack{B\subset I\\ |B|\ge\alpha |I|}}
                          \frac{E_h(B)}{|I|^h}\right)
   &=\logp{\,\nu_{1,h}l-(h-1)\log D+
               h(\log h)\Phi^{-1}(\alpha)\sqrt l\,}
                                    +o(\sqrt l).                  \label{eq:mindensity}
\end{align}
\end{thm}

The two normal distribution functions come from different
choices. For a typical entry the relevant statistic is the sum
of $h$ independent prime factor counts. For a set $B$ we can
restrict each count separately. Conversely, if $B$ has positive
density above a prescribed quantile, it contains many tuples
with every count above that quantile.

\subsect{The proof and its application}
We count two representations by putting factors into a matrix
whose row and column products are the two tuples. Large entries
form a bipartite graph. In each component, a spanning tree
lets us use all but one of the interval restrictions.
A second use of the tree, with edges ordered by size, handles
matrices near the boundary where a large entry can be much
smaller than a power of $X$. For the reverse inequality we
average the reciprocal multiplicity, once for each distinct
product. Sections~\ref{sec:matrices}--\ref{sec:density} give
these arguments.

Section~\ref{sec:characters} turns the fourth moment into a
lower bound on the number of primitive characters for which
a given sum is large. Section~\ref{sec:polynomials} applies
the result to a possible bias of $\lambda(P(n))$ or $\mu(P(n))$.
The input to the character sum consists of large prime factors
of $P(n)$, a signed choice between one and two small primes,
and a short interval for the remaining quotient.

\subsect{Related questions}
The fixed-proportion case of Theorem~\ref{th:typical} is
already in Research Note~54 of the repository
\texttt{bilbillm/math} \cite[Theorem~1]{Note54}. That paper
also allows sides of unequal lengths and studies the
transition obtained by imposing a moving lower bound on
the prime factors. The parameter varied here is the
relative length of the interval. Its decay contributes
$-(h-1)\log D$ in \eqref{eq:balance}, which can change
the sign of the statistic even when all primes are allowed.
The counting argument shares the graph estimate and the
separation of a matching from a complete graph with
\cite[Sections~3--5]{Note54}. We retain the short interval
conditions in the graph and use a fractional moment for
the connected contribution. We also consider the extremal
density problem in Theorem~\ref{th:density} and weights given
by polynomial roots.

Pippenger \cite{Pippenger} determined the order of the
average loss of information on multiplying two independent
uniform inputs from $[1,X]$. For the two-factor table,
\cite[Section~7]{Note54} points to a weighted collision estimate
of Mastrostefano \cite{Mastro} in the study of maximality for
random product sets. See also
\cite{Note54a} for the related question of random retention
with several factors. Ford \cite{Ford} and Koukoulopoulos
\cite{Kouk} study counts of distinct products through
divisors and localized factorizations. Schlitt \cite{Schlitt}
studies multiplication tables with restricted prime factors.
Ford \cite{FordExt} uses energy estimates and thinning to
construct sets with nearly as many products as unordered
pairs. Agustin \cite{Agustin} studies repeated products on a
different scale, with $X$ comparable to $H^2$.
A statement with probability $1-o(1)$ in our model can
leave open the order of magnitude of the set of distinct
products. Corollary~\ref{cor:table} gives a relative
asymptotic for the latter set when $\Phi(z_{1,h})$ stays
bounded away from zero.

For dense subsets of an interval see Pomerance and
S\'ark\"ozy \cite{PS}. In an arbitrary arithmetic progression,
Xu and Zhou \cite[Theorems~1.8 and~1.9]{XZ} extract subsets
with small multiplicative energy. Their positive-density
estimate has the logarithmic exponent $2\log 2-1$.
For short intervals, Soundararajan and Xu
\cite[Proposition~4.1 and Remarks~4.3--4.4]{SX} obtain the
two-factor threshold on either side of this exponent, with
a fixed margin. They also give the sixth-moment obstruction
at $\tfrac32\log 3-1$ by counting products with a typical
number of prime factors. We use this obstruction in the
lower bound, keeping track of the quantile of each input.
Theorem~\ref{th:density} determines the dependence on the
prescribed density at the $\sqrt l$ scale for every fixed $h$.

For the full interval, Pandey, Wang and Xu
\cite[Theorem~1.3]{PWX} obtain Gaussian moments of order $2h$
when $H\to\infty$ and $H L^{2h^2+2}=o(X)$.
Shala \cite{Shala} uses a restriction on prime factors in the
study of large fluctuations. A Gaussian limit in distribution
for the sum itself, as in Harper, Soundararajan and Xu
\cite[Theorem~1.1]{HSX}, can hold even when large values
dominate its higher moments.

The application to polynomial values concerns a fixed
polynomial. Browning, Sofos and Ter\"av\"ainen \cite{BST}
study averages in polynomial families. Vojdanovski
\cite{Vgit} treats correlations of fixed shifts in the
ordinary Chowla problem. Our final application relies on the
cofactor approximation of \cite[Theorem~1.1]{Cofactor} to
shorten the argument of the sign. The results on multiplicities,
extremal density and primitive characters are independent
of that preprint.

\section{Weights from roots of a polynomial}\label{sec:weights}

Let $P\in\Z[T]$ be nonconstant, of degree $b$, and have no
repeated factor over $\mathbb Q$. Let $k$ count its irreducible
factors over $\mathbb Q$. Put
\begin{equation}\label{eq:rho}
 \rho(d)=\#\{u\bmod d:P(u)\equiv0\bmod d\},\qquad
 R(n)=\prod_{p\mid n} R(p),\qquad R(p)=\sup_{a\ge1}\rho(p^a).
\end{equation}
For $P(T)=T$ we have $R(n)=1$ for every $n$. We use
$R(1)=1$ and
\begin{equation}\label{eq:weightfacts}
 0\le R(p)\le R_0=O_P(1),\qquad \rho(d)\le R(d),\qquad
 R(de)\le R(d)R(e).
\end{equation}
Indeed, choose $A,B\in\Z[T]$ with $AP+BP'=c$ for a nonzero
integer $c$. If $v_p(c)=a$ and $i>2a$, a root modulo $p^i$
has derivative of valuation at most $a$. By Hensel's lemma
it agrees with a $p$-adic root modulo $p^{i-a}$. This gives
$\rho(p^i)\le b p^a$. For $p\nmid c$ every root lifts uniquely.
The last inequality in \eqref{eq:weightfacts} follows since
each nonzero $R(p)$ is at least one.

Outside a finite set of primes $R(p)=\rho(p)$ is the total
number of prime ideals of residue degree one over $p$ in the
$k$ fields obtained by adjoining a root of each factor of $P$,
counted separately. For a factor with leading coefficient $a$
and root $\theta$, apply Dedekind's theorem to $a\theta$,
which is integral \cite[Theorem~1]{Conrad}. Away from $a$
the change of variable preserves the root count. Exclude
also the indices, discriminants and pairwise resultants
\cite{Neu}. The prime ideal theorem for fixed fields
and partial summation give
\begin{equation}\label{eq:mertens}
 \sum_{p\le x}\frac{R(p)}p=k\log\log x+O_P(1),\qquad
 \sum_{p\le x}\frac{R(p)\log p}p=k\log x+O_P(1).
\end{equation}
Prime ideals of higher residue degree contribute bounded
sums. One can use the fixed-field error
$O_P(x\exp(-c_P\sqrt{\log x}))$ in the prime ideal theorem
\cite{LagariasOdlyzko}, as stated with the possible
exceptional zero in \cite[Theorem~1.1]{HulseMurty}. For a
fixed field such a zero is absorbed in the error.

\subsect{Short sums}
Set $W(B)=\sum_{n\in B}R(n)$ for $B\subset I$, and $W=W(I)$.
We will use Shiu's theorem \cite[Theorem~1]{Shiu} in the
following form. For a fixed nonnegative multiplicative function
$g$ with bounded values on prime powers and
$\sum_{p\le x}g(p)/p=\kappa\log\log x+O(1)$,
\begin{equation}\label{eq:shiu}
 \sum_{x<n\le x+y}g(n)\ll
    \frac{y}{\log(2x)}\exp\left(\sum_{p\le 2x}\frac{g(p)}p\right)
     \ll_g y(\log(2x))^{\kappa-1}
\end{equation}
for $x^\delta\le y\le x$, $x\ge2$, and fixed $0<\delta<1$.
The first inequality is uniform if all prime power values are
bounded by a common constant. Indeed the hypotheses on prime
powers and growth in that theorem follow uniformly from
$g(n)\le C_g^{\omega(n)}\ll_{C_g,\eps} n^\eps$ with $C_g\ge1$.
Only the constants in these two hypotheses are needed in
the proof in \cite[Sections~4--5]{Shiu}.
To respect the restriction (1.1) of that paper, take a
prime modulus $k$ between $x^{\delta/4}$ and $2x^{\delta/4}$.
Apply the theorem with upper endpoint $x+y$ and parameters
$\alpha=1/4$, $\beta=\delta/2$, and sum over reduced classes.
The multiples of $k$ contribute
$O((y/k+1)x^{\delta/8})=o(y/\log x)$.
When $g$ varies we keep the exponential sum over primes.
Shorter intervals can be enlarged to the
length in \eqref{eq:shiu}. The same bound in a dyadic interval,
summed over dyadic scales, gives an upper bound for
$\sum_{n\le x}g(n)$ with $y=x$ on the right. We shall also use
\begin{equation}\label{eq:divisor}
 \sum_{\substack{n\in I\\d\mid n}}R(n)
               \ll R(d) (H/d)L^{k-1} \qquad (d\le X^{1/2})
\end{equation}
by \eqref{eq:weightfacts} and \eqref{eq:shiu} for the quotient.

\begin{lem}\label{lem:ek}
Uniformly in \eqref{eq:range} one has
$W\sim c_P H L^{k-1}$ with a positive constant $c_P$.
For $n\in I$ chosen with probability $R(n)/W$,
\begin{equation}\label{eq:ek}
                \frac{\Omega(n)-k l}{\sqrt{k l}}
                     \quad\text{converges in law to }N(0,1).
\end{equation}
The same holds for $\omega(n)$. For $m$ the product of $h$
independent such choices we have
$\E(\Omega(m)-\omega(m))\ll_{P,h}1$.
\end{lem}

\begin{proof}
We first obtain an estimate for the mean with a fixed number
of primes prescribed. For $\Re s>1$,
\begin{equation}\label{eq:zeta}
   \sum_{n\ge1} R(n)n^{-s}
       = G(s)\prod_{i=1}^k\zeta_{K_i}(s),
\end{equation}
where $K_i$ are the fields above. The Euler factors on the
two sides before inserting $G$ agree to
first order outside finitely many primes, so the Dirichlet series
for $G$ converges absolutely for $\Re s>1/2$ and $G(1)>0$.
The sum up to $x$ of the coefficients of $\zeta_{K_i}$ is
linear in $x$ up to a power saving, by Landau's ideal
counting theorem. For the required fixed-field form take
any sufficiently small fixed $\delta<1/(3[K_i:\mathbb Q])$
in \cite[Proposition~1.7]{HulseMurty}. For $\mathbb Q$ the sum
is $\lfloor x\rfloor$.
Consequently
\begin{equation}\label{eq:wmean}
   \sum_{n\le x}R(n)=x Q_{k-1}(\log x)+O_P(x^{1-\delta})
                                                   \qquad (x>0)
\end{equation}
for a polynomial of degree $k-1$ with positive leading
coefficient $c_P$ and some $0<\delta<1/2$.

For clarity, the convolution step for two nonnegative
sequences with summatory functions $xA(\log x)$ and
$xB(\log x)$ up to $O(x^{1-\eta})$ follows by splitting the
hyperbola at $\sqrt x$. In the first sum over $d\le\sqrt x$
the errors are
$O(x^{1-\eta}\sum_{d\le\sqrt x}a_d/d^{1-\eta})
\ll x^{1-\eta/2}(1+\log x)^{O(1)}$, where $a_d$ are the
first coefficients. Each sum of $a_d(\log d)^j/d$ is a
polynomial in $\log\sqrt x$ with a power-saving error by
partial summation. The second sum works in the same way
and one subtracts the product of the two partial sums.
The pole at one gives the degree and leading coefficient.
The last convolution with $G$ preserves a power saving by
absolute convergence. The formula extends to $0<x<1$ since
$x^\delta(1+|\log x|)^{k-1}$ is bounded there.
Subtracting the endpoint estimates proves the assertion on $W$.

Fix an integer $r\ge1$. Let $d$ be squarefree with at most
$r$ prime factors, all larger than a fixed $p_0(P)$.
The Dirichlet series imposing $d\mid n$ gains the factor
\[
  \sum_{j\ge1} b_d(j)j^{-s}
        =\prod_{p\mid d}\frac{R(p)p^{-s}}{1+(R(p)-1)p^{-s}}.
\]
Write $\beta(d)$ for this product at $s=1$.
For $p_0$ sufficiently large,
\[
 \sum_j |b_d(j)|j^{-1+\delta}\ll_r d^{-1+\delta},\qquad
 \sum_j |b_d(j)|(\log(2j))^a/j
               \ll_{r,a}(\log(2d))^a/d
\]
for each fixed nonnegative integer $a$. These bounds follow
from the geometric series at each prime. In estimates from
here on constants may depend on $P,h,C$.
Inserting \eqref{eq:wmean} in the convolution and taking the
difference at $X,X+H$ gives, for $d\le X^{1/2}$,
\begin{equation}\label{eq:beta}
 \Pp(d\mid n)=\beta(d)+
 O_r\left(\frac{\log(2d)}{d L}+\frac{D X^{-\delta/2}}d\right).
\end{equation}
Indeed, replacing $\log(x/j)$ by $\log x$ in the polynomial
part of the derivative costs
$O_r(L^{k-1}\log(2d)/(dL))$ after summing with $b_d(j)/j$,
by expansion in powers of $\log j$.

Take $z=X^{\exp(-l^{1/4})}$ and count the prime divisors
in $(p_0,z]$. For any fixed $r$, opening the $r$-th moment
of this count compares it with the sum of independent Bernoulli
variables of means $\beta(p)$. For repeated indices take
each prime just once in $d$. By \eqref{eq:beta} the error is
\[
     \ll_r (1+l)^r\big(\exp(-l^{1/4})+D X^{-\delta/2}\big),
\]
which remains negligible after centering. The independent
sum has mean and variance $k l+O_P(1+l^{1/4})$ by
\eqref{eq:mertens}, and its normalized moments converge to
the Gaussian moments, by expanding and keeping the pairings.
The method of moments gives \eqref{eq:ek} for this count.
The omitted prime divisors up to $\sqrt X$ have expectation
$O_P(1+l^{1/4})$ by \eqref{eq:divisor} and
\eqref{eq:mertens}. At most two larger primes can occur.

For a single input, the expected contribution of powers
$p^a\mid n$ with $a\ge2$ and $p^a\le\sqrt X$ is bounded, by
\eqref{eq:divisor}. For larger powers use $R(n)\ll_\eps X^\eps$
and a count of multiples. The contribution is
\[
 \ll_\eps X^\eps
      \sum_{\substack{\sqrt X<p^a\le2X\\a\ge2}}
                          (1/p^a+1/H)=o(1)
\]
for small fixed $\eps>0$, by dyadic summation since there are
$O(\sqrt y\log(2y))$ such powers up to $y$. Finally the number
of shared primes for two independent inputs has bounded
expectation. For $p\le\sqrt X$ sum $O_P(1/p^2)$ and for larger
$p$ use the bound of two per input. This proves the last claim
and completes the proof.
\end{proof}

\begin{lem}\label{lem:tails}
For some $\delta>0$ the product of $h$ independent inputs
of law $R(n)/W$ satisfies
\[
                   \E\exp\{\delta(\Omega(m)-\omega(m))\}\ll1 .
\]
For each sufficiently small fixed real $t$ one has
\begin{equation}\label{eq:mgf}
             \E\exp\{t(\Omega(n)-kl)\}\ll_t\exp(O_P(t^2 l)),
\end{equation}
where the constant in $O_P$ is uniform for such $t$.
\end{lem}

\begin{proof}
Put $d(n)=\prod_{p^a\parallel n,\ a\ge2}p^a$.
For any sufficiently small fixed $\theta>0$,
\[
               \E d(n)^\theta\ll1,\qquad
                   \E\gcd(n_1,n_2)^\theta\ll1 .
\]
For the first inequality sum $d^\theta\Pp(d\mid n)$ over
integers with each prime appearing at least twice.
For $d\le\sqrt X$ this is bounded by
$\ll\sum R(d)d^{-1+\theta}$ on that support by
\eqref{eq:divisor}. It converges for $\theta<1/2$ by the
Euler product. For larger $d$ use
$\Pp(d\mid n)\ll_\eps X^\eps(1/d+1/H)$ and the bound
$O(\sqrt y)$ for their number up to $y$, obtained by writing
$d=a^2b^3$ with $b$ squarefree. Dyadic summation gives $o(1)$.
For the second inequality sum $d^\theta\Pp(d\mid n)^2$
over all $d\le2X$ and use the same split at $\sqrt X$,
now with the squared probabilities.
Since
\[
      2^{\Omega(m)-\omega(m)}
               \le\prod_i d(n_i)\prod_{i<j}\gcd(n_i,n_j),
\]
H\"older's inequality gives the first assertion. For
$\omega(n)$ in \eqref{eq:mgf}, apply \eqref{eq:shiu} to
$R(n)\exp(t\omega(n))$, giving the bound
$\ll_t\exp(k(e^t-1-t)l)$. Cauchy's inequality and the
first assertion let us replace $\omega(n)$ by $\Omega(n)$.
\end{proof}

\section{Counting two representations}\label{sec:matrices}

For $\bn,\bb\in I^h$ with equal products call a matrix
$(a_{ij})$ of positive integers a representation of the pair
if
\[
           n_i=\prod_j a_{ij},\qquad b_j=\prod_i a_{ij}.
\]
Such a matrix exists. At each prime we distribute its exponent
between the cells to match the row and column sums of valuations.
This can be done by matching individual copies on the two sides.
We count with possible multiplicity when using matrices for
an upper bound.

Fix $B>3C+10$ and set $Z=L^B$. Join row $i$ to column $j$
if $a_{ij}\ge Z$. Each component of this bipartite graph has
equal numbers of rows and columns. In fact, the sum of the
logarithms of its entries on edges is the number of its rows
times $L$, up to $O_h(\log Z)$, and also the number of its
columns times $L$ with the same error. In particular there are
no isolated vertices. Let $\pi$ be the resulting partition of
the row indices into components. For a block $S\in\pi$ put
$t_S=|S|$, $m_S=\prod_{i\in S}n_i$, and let $c=|\pi|$.

For a given $\pi$ let $r_\pi(\bn)$ count the ordered tuples
$\bb$ with the same product as $\bn$ for which at least one
matrix has this partition. Define $r_\pi^\circ$ by omitting
permutations of $\bn$. In the expectation below, the inputs
are independent with weights $R(n)/W$.
\begin{prop}\label{prop:count}
For some constant $A=A(P,h,C)$ and every partition $\pi$,
\begin{equation}\label{eq:tilt}
 \E\left(r_\pi(\bn)\prod_{S\in\pi}t_S^{-\Omega(m_S)}\right)
                    \ll l^A (D L)^{-(h-c)} .
\end{equation}
For the partition into $h$ singletons one has in addition
\begin{equation}\label{eq:single}
                      \E r_\pi^\circ(\bn)\ll l^A/D .
\end{equation}
The same bounds hold if the expectation is written as a sum
over pairs with weight $W^{-h}\prod_i R(n_i)$ and the numerator
of this weight is replaced by
\[
                 \prod_i \sqrt{R(n_i)R(b_i)}.
\]
\end{prop}

The product over $S$ in \eqref{eq:tilt} is essential. For
a component with $t$ rows we charge $t$ possible assignments
per prime factor, independently of the sizes of other
components. A single charge of $h$ throughout gives weaker
information for disconnected graphs.

\subsect{One connected component}
For a pair of tuples the numerator of either weight in the
proposition is bounded by $\prod_{i,j}R(a_{ij})$ by
\eqref{eq:weightfacts}. Keep the factors $t^{-\Omega(a_{ij})}$
on the edges of a component with $t$ rows and discard them
on entries below $Z$. Fix these small entries and the graph.
The weight on an edge in this component is now
\[
                  f_t(a)=R(a)t^{-\Omega(a)} .
\]
This is multiplicative and \eqref{eq:shiu} applies with
$\kappa=k/t$.

For each edge $e$ write $a_e\in [\exp(j_e),\exp(j_e+1))$
with $j_e$ an integer. In particular $j_e\ge\log Z-1$.
For each vertex $v$ let $u_v$ be the product of the entries
below $Z$ in that row or column. The necessary conditions
on the $j_e$ are
\begin{equation}\label{eq:linear}
               \sum_{e\ni v}j_e=L-\log u_v+O_h(1).
\end{equation}
Fix the $j_e$ and choose a spanning tree $\cT$ of the
component. For edges outside the tree sum $f_t(a_e)$ over
their full intervals. For a tree edge incident to a leaf of
the remaining tree the condition at the leaf restricts $a_e$
to an interval of length $O(\exp(j_e)/D)$. Proceed by removing
one leaf at a time, keeping the values chosen so far fixed.
At each step the bound for the remaining sum is uniform in
these values. The last vertex imposes no further condition
in this upper bound. Since $\exp(j_e)\ge Z/\mathrm e$ and
$D\le L^C$, the intervals can be enlarged if necessary and
\eqref{eq:shiu} gives the total bound
\begin{equation}\label{eq:inside}
  \ll D^{-(2t-1)}
         \left(\prod_e \exp(j_e)\right)
         \prod_e j_e^{\,k/t-1}.
\end{equation}
Here and in the next lemma products over edges are confined
to this component. Summing \eqref{eq:linear} over its rows
bounds the product of exponentials by
$O_h(X^t/\prod_{v\ {\rm row}}u_v)$.

\begin{lem}\label{lem:tree}
For a fixed connected component as above, uniformly in its
small entries, one has
\begin{equation}\label{eq:tree}
     \sum_{\mathbf j\ {\rm satisfying}\ \eqref{eq:linear}}
              \prod_e j_e^{\,k/t-1}\ll l^{O_h(1)} L^{kt-2t+1}.
\end{equation}
The sum runs over the ranges of the positive integers $j_e$
just specified.
\end{lem}

\begin{proof}
Place each $j_e$ in a dyadic range $J_e\le j_e<2J_e$.
There are $O_h((1+l)^{t^2})$ choices. For any spanning tree
the $j_e$ outside the tree leave $O_h(1)$ choices for the
remaining variables, by removing leaves in \eqref{eq:linear}.
The contribution from these ranges is therefore at most
\begin{equation}\label{eq:ratio}
             \ll \frac{\prod_e J_e^{k/t}}
                           {\prod_{e\in\cT}J_e}.
\end{equation}
Choose the tree by adding edges in decreasing order of $J_e$
whenever they join distinct components.

For $1\le u\le 2L$ consider the graph of edges with $J_e\ge u$.
Let $m(u)$ be the number of edges and $c(u)$ the number of
components, counting isolated vertices even when the last incident
edge has disappeared. The chosen tree has
exactly $2t-c(u)$ edges at this level, since the edges
already accepted span each component of the level graph.
The logarithm of the ratio in \eqref{eq:ratio} is
\begin{equation}\label{eq:integral}
       \int_1^{2L}\left(\frac{k}{t}m(u)-2t+c(u)\right)\frac{du}{u}.
\end{equation}

It suffices to consider dyadic ranges with a solution of
\eqref{eq:linear}. For $u\le L/(10h^2)$ every component at
this level is balanced. Indeed, summing \eqref{eq:linear}
over its rows and subtracting the sum over its columns
leaves at most $2h^2 u+O_h(\log Z)$ in absolute value for
the difference of the counts times $L$. This is less
than $L$. If the row counts are $t_1,\ldots,t_{c(u)}$ then
\[
 m(u)\le\sum_i t_i^2,\qquad
 t^2-\sum_i t_i^2
       =\sum_i t_i(t-t_i)\ge t(c(u)-1).
\]
Since $k\ge1$, the integrand in parentheses in
\eqref{eq:integral} is at most $kt-2t+1$ on this range.
The rest of the integral is $O_{h,k}(1)$. This proves
\eqref{eq:tree}, including the case $kt-2t+1<0$.
\end{proof}

\subsect{Restoring the small entries}
Multiply \eqref{eq:inside} and \eqref{eq:tree} over components,
using the row bounds on the exponentials. Every entry below
$Z$ occurs once in a row denominator. Summing over those
entries costs at most
\[
       \left(\sum_{a< Z} R(a)/a\right)^{h^2}
                      \ll (\log(2Z))^{k h^2}\ll l^{O_{h,k}(1)}
\]
by \eqref{eq:mertens}. Thus the total weighted count before
division by $W^h$ is
\[
              \ll l^{O(1)} X^h D^{-2h+c} L^{kh-2h+c}.
\]
There are only boundedly many graphs. Lemma~\ref{lem:ek}
gives \eqref{eq:tilt}.

If all blocks are singletons the graph is a matching.
After relabelling the columns, write
$n_i=a_{ii}u_i$, $b_i=a_{ii}v_i$ where $u_i,v_i$ contain
only the entries below $Z$ in the row and column.
For a pair other than a permutation some $u_i\ne v_i$.
Then
\[
             0<|u_i-v_i|\le \min(u_i,v_i)/D .
\]
The two products use disjoint entries. For this row and
column the sum over small entries with $u_i=u$, $v_i=v$
has weight at most
$\tau_s(u)\tau_s(v)/(uv)$ for a fixed integer $s=s(P,h)$,
where $\tau_s$ counts ordered factorizations into $s$ positive
integers. This follows by bounding $R$ by $\tau_{\lceil R_0\rceil}$
and convolving $h-1$ copies.

For $Y\le u<2Y$ the allowed $v$ lie in $[Y/2,4Y]$.
For each nonzero difference, Cauchy's inequality gives a
bound $O_s(Y(\log(2Y))^{s^2-1})$ before division by $uv$,
since $\tau_s^2\le\tau_{s^2}$ and
$\sum_{n\le x}\tau_{s^2}(n)\ll_s x(\log(2x))^{s^2-1}$.
The divisor inequality follows by assigning two factorizations
to an $s$ by $s$ matrix as at the start of this section.
There are $O(Y/D)$ nonzero differences. Summing over dyadic
$Y\le Z^{h-1}$ gives $O(l^{O(1)}/D)$ for the chosen row
and column. This proves \eqref{eq:single} and completes
Proposition~\ref{prop:count}.

\subsect{A fractional moment for the connected graph}
Only the one-block term will need a bound independent of
$l$. The distinction between a complete graph and a matching
in the level count also occurs in the fixed-proportion
problem in \cite[Sections~3--5]{Note54}. Here we use
Cauchy's inequality at the scale above which only a
matching survives. In particular we keep all $2h-1$
interval restrictions even when $D\to\infty$.

\begin{lem}\label{lem:connected}
Let $\pi_1$ have one block. With $F$ from
\eqref{eq:balance},
\[
          \E\sqrt{r_{\pi_1}(\bn)\exp(-F(m))}\ll1,
\]
where the square root is taken inside the expectation.
\end{lem}

\begin{proof}
Fix a connected graph and dyadic ranges $J_e$ as in
Lemma~\ref{lem:tree}. Let $r_{\cJ}$ count representations
admitting these data, writing $\cJ$ for the graph and ranges
together. Define
\[
  U_0=\frac L{10h^2},\qquad
  U_1=
   \begin{cases}
     \min(U_0,\min_e J_e),&\text{if the graph is complete},\\
     1,&\text{otherwise}.
   \end{cases}
\]
The ranges count only edges with entries at least $Z$.
Write $V_{\cJ}=r_{\cJ}\exp(-F(m))$ and let $P_{\cJ}=1$
if the graph is complete and $P_{\cJ}=l^{A}$ otherwise,
where $A$ is a sufficiently large fixed constant. This
factor allows for summing the small entries. The proof of
\eqref{eq:tilt}, before summing over the dyadic ranges,
gives
\begin{equation}\label{eq:deficit}
 \E V_{\cJ}\ll P_{\cJ}
      \exp\left(-\int_1^{U_0}
       \left(\frac{k}{h}(h^2-m(u))-(c(u)-1)\right)\frac{du}{u}\right).
\end{equation}
In fact \eqref{eq:ratio} gives \eqref{eq:integral} with $t=h$.
Normalizing by $W^h$ and multiplying by $(DL)^{h-1}$
subtracts $(kh-2h+1)\log L$ in that integral, up to $O(1)$.
Only ranges for which a representation exists have to be
considered.

The integrand in parentheses is nonnegative. It is at least
$1/h$ unless the level graph is complete or a perfect
matching. Indeed for $1<c(u)<h$ we have
$\sum_i t_i(t_i-1)<h(h-c(u))$ since each $t_i\le h-c(u)+1$
and at least one $t_i$ is strictly smaller. This makes the
edge bound in Lemma~\ref{lem:tree} strict. As $u$ increases
through $(U_1,U_0]$, a complete graph is impossible and a
perfect matching, once reached, must persist by balance. Let
$(T,U_0]$ be the final segment with a perfect matching,
ignoring the endpoint of measure zero and taking $T=U_0$ when there is no such segment. We have
\[
             \E V_{\cJ}\ll P_{\cJ}(U_1/T)^{1/h}.
\]

Suppose $T<U_0$. Every edge outside the matching has
$J_e\le T$. There is at least one such edge since the
original graph is connected and $h\ge2$. Hence
$T\ge(\log Z-1)/2$. Every entry outside the matching,
including the small entries, is below $\exp(4T)$.
Each matching entry has logarithm at least $U_0$.
Let $B_T(\bn)$ count, over all rows, prime divisors above
$\exp(4T)$, once per prime in each row. These primes must
be on matching edges. For a fixed $1<z<h$ use
\eqref{eq:shiu} on the original inputs, with weight
$R(n)z^{-\omega_{>}(n)}$, where $\omega_{>}$ counts just
these primes. Equations~\eqref{eq:mertens} and
\eqref{eq:shiu} give
\begin{equation}\label{eq:ordinarytilt}
                 \E z^{-B_T}\ll (T/L)^{hk(1-1/z)}.
\end{equation}
On the other hand, repeating \eqref{eq:deficit} with
$z^{B_T}$ inserts $z^{\omega_{>}(a)}$ in the weights
$f_h(a)$ of the $h$ matching entries. For each such
entry, whether it is on or off the spanning tree, the
exponential in \eqref{eq:shiu} increases by at most
$O((L/T)^{k(z-1)/h})$ as a multiplicative factor. Thus
\[
      \E V_{\cJ} z^{B_T}\ll
                  P_{\cJ}(U_1/T)^{1/h}(L/T)^{k(z-1)} .
\]
By Cauchy's inequality,
\[
  \E\sqrt{V_{\cJ}}\ll\sqrt{P_{\cJ}}(U_1/T)^{1/(2h)}
                   (T/L)^{k(h(1-1/z)-(z-1))/2}
             \ll\sqrt{P_{\cJ}}(U_1/L)^\delta
\]
for some $\delta>0$, since $(z-1)(h/z-1)>0$.
The last bound also holds when $T=U_0$ by
\eqref{eq:deficit} alone.

If the graph is incomplete, summing over all the ranges
costs at most a fixed power of $l$, absorbed by $L^{-\delta}$.
For a complete graph group the ranges by
$2^{-j-1}L<U_1\le 2^{-j}L$. There are at most
$O_h((1+j)^{h^2})$ choices for each $j\ge0$, since every
$J_e\ge U_1$. The sum converges by the factor $2^{-j\delta}$.
Subadditivity of the square root completes the proof.
\end{proof}

\section{The multiplicity of a typical entry}\label{sec:law}

\begin{thm}\label{th:weighted}
Theorem~\ref{th:typical} holds for independent inputs of law
$R(n)/W$ with the same $F(m)$ in \eqref{eq:balance} and
$\delta=\delta(P,h,C)>0$. In particular
\[
  \Pp(U)=\Phi(z_{k,h})+o(1).
\]
If $z_{k,h}\to z\in\R$ then
$\log r(m)/((\log h)\sqrt{hk l})$ converges in law to
$[G-z]_+$ with $G$ standard normal. The multiplicity $r(m)$
still counts all ordered representations without weights.
\end{thm}

\subsect{Comparing partitions}
For a block $S$ of size $t$ define
\[
    F_S=(\log t)\Omega(m_S)-(t-1)\log(DL),\qquad
    F_\pi=\sum_{S\in\pi}F_S .
\]
In particular $F_\pi=F(m)$ for one block and $F_\pi=0$
for the partition into singletons. Write
\[
          x=\log D/l,\qquad
          f_t(x)=kt\log t-(t-1)(1+x).
\]
We have $f_1=0$. For $1<t<h$ one has
\begin{equation}\label{eq:strict}
       f_t(x)<\frac{t-1}{h-1}f_h(x),
\end{equation}
with a positive gap independent of $x$. Indeed,
$t\log t/(t-1)$ increases strictly for $t>1$, as its
derivative has the sign of $t-1-\log t$.
Let
$\theta_\pi=(h-|\pi|)/(h-1)$. For every intermediate
partition $1<|\pi|<h$, summing \eqref{eq:strict} gives
\[
  F_\pi-\theta_\pi F(m)
      =-\eta_\pi l+\sum_{i=1}^h a_i(\Omega(n_i)-kl)
\]
for fixed $\eta_\pi>0$ and $a_i=O_h(1)$. By independence
and \eqref{eq:mgf} we have for all sufficiently small
fixed $s>0$
\begin{equation}\label{eq:less}
      \E\exp\{s(F_\pi-\theta_\pi F(m))\}
                            \ll_s\exp(-s\eta_\pi l/2).
\end{equation}

\subsect{Upper tail and uniqueness}
For each partition, there are constants $\theta\in(0,1]$
and $\delta>0$ such that
\begin{equation}\label{eq:markov}
              \E\left[(r_\pi^\circ\exp(-\theta F(m)))^\delta\right]
                      \ll1.
\end{equation}
For a single block use Lemma~\ref{lem:connected} with
$\theta=1$. For intermediate partitions take $\theta=\theta_\pi$.
By H\"older's inequality the left side is at most
\[
    \left(\E r_\pi^\circ\exp(-F_\pi)\right)^\delta
    \left(\E\exp\left\{\frac{\delta}{1-\delta}
               (F_\pi-\theta_\pi F(m))\right\}\right)^{1-\delta}.
\]
The first factor costs a fixed power of $l$ by
\eqref{eq:tilt}, and \eqref{eq:less} absorbs this cost
when $\delta$ is small enough.

For the partition into singletons put $\theta=1/(2(h-1))$.
For small fixed $s>0$ we have by \eqref{eq:mgf}
\[
      \E\exp(-s\theta F(m))
          \ll_s D^{s/2}
                 \exp\{-s\theta\nu_{k,h}l+O_{h,P}(s^2 l)\}.
\]
Since $\nu_{k,h}>0$, taking $s=\delta/(1-\delta)$ small
enough and applying H\"older as above with
\eqref{eq:single} proves \eqref{eq:markov} also in
this case. The factor involving $D$ is now $D^{-\delta/2}$.

The number of permutations is at most $h!$. Since
$\theta F\le [F]_+$ in each case, \eqref{eq:markov} and
Markov's inequality give the upper tail of \eqref{eq:typical}.
A nonpermutation on $F(m)\le-y$ implies
$r_\pi^\circ\exp(-\theta F(m))\ge\exp(\theta y)$ for
at least one partition. This proves \eqref{eq:unique}.

\subsect{A reciprocal count}
Put $J_m=\Omega(m)-\omega(m)$. For every tuple of
positive weight,
\begin{equation}\label{eq:overlap}
             R(m)\le\prod_i R(n_i)\le R_0^{J_m}R(m).
\end{equation}
The loss at a prime occurring in $a$ inputs is $R(p)^{a-1}$.
The sum of these excess counts is at most $J_m$.

By summing over products once, using all $r(m)$ representations,
we obtain
\begin{align}
  \E\left[\frac{\exp(F(m))}{r(m)(h R_0)^{J_m}}\right]
     &\le\frac{(DL)^{1-h}}{W^h}
            \sum_{X^h<m\le (X+H)^h}R(m)h^{\omega(m)}
               \ll 1.                                           \label{eq:recip}
\end{align}
For the last inequality use \eqref{eq:shiu} with
$\kappa=kh$ on an interval of length $\asymp_h X^h/D$,
splitting it into boundedly many pieces if needed.
Markov's inequality and Lemma~\ref{lem:tails} bound
$\Pp(F(m)-\log r(m)>y)$ by $O(\exp(-\delta y))$
for some $\delta>0$. Indeed either $J_m\log(hR_0)>y/2$
or the variable in \eqref{eq:recip} exceeds $\exp(y/2)$.
Since $r(m)\ge1$, this completes \eqref{eq:typical}.
Lemma~\ref{lem:ek} gives the stated limits by the argument
for Corollary~\ref{cor:table}. Taking $P(T)=T$ proves
Theorem~\ref{th:typical}.

\subsect{Conditional entropy}
Write $\mathcal H(\bn\mid m)$ for conditional Shannon entropy
in natural units. The same proof gives
\begin{equation}\label{eq:entropy}
                    \mathcal H(\bn\mid m)=\E[F(m)]_++O(1).
\end{equation}
Here the expectation is of the positive part. Indeed, every
representation of a product of positive weight has positive
weight. By \eqref{eq:overlap} the conditional probability of
each such tuple is within a factor $R_0^{J_m}$ of $1/r(m)$.
The expected absolute error in replacing its negative
logarithm by $\log r(m)$ is at most $\E J_m\log R_0=O(1)$.
Integrating \eqref{eq:typical} gives \eqref{eq:entropy}.
For uniform inputs on an interval of fixed relative length
this recovers the bounded-error estimate of
\cite[Theorem~1]{Note54}. Formula~\eqref{eq:entropy} also
applies through the change of regime as $D$ grows.

\section{How much of the interval can be retained?}\label{sec:density}

For $B\subset I$ put
\[
 c_B(m)=\sum_{\substack{\bn\in B^h\\n_1\cdots n_h=m}}
                  \prod_i\sqrt{R(n_i)},\qquad
 E_h(B;R)=\sum_m c_B(m)^2.
\]
Let $E_h^\circ(B;R)$ be the sum over pairs obtained by
omitting all permutations in the square. The contribution
of permutations is $h! W(B)^h+o(W^h)$ uniformly, since
$\max_{n\in I}R(n)\ll_\eps X^\eps$ and tuples with two
equal inputs have total weight $o(W^h)$.

\begin{thm}\label{th:energy}
For fixed $0<\alpha<1$ and $a=\Phi^{-1}(\alpha)$, write
\[
         b(a)=\nu_{k,h}l-(h-1)\log D+h(\log h)a\sqrt{k l}.
\]
Uniformly in \eqref{eq:range},
\begin{equation}\label{eq:energy}
   \log\left(\min_{\substack{B\subset I\\W(B)\ge\alpha W}}
                  \frac{E_h(B;R)}{W^h}\right)
              =[b(a)]_+ + o(\sqrt l).
\end{equation}
There exist sets $B\subset I$ with $E_h^\circ(B;R)=o(W^h)$ and
\begin{equation}\label{eq:mass}
               W(B)/W=\Phi(z_{k,h}/\sqrt h)+o(1).
\end{equation}
Every sequence of subsets with $E_h(B;R)=O(W^h)$ satisfies
the corresponding upper bound on its mass.
\end{thm}

\begin{proof}
For a real $u$ define
\[
         B(u)=\{n\in I:\Omega(n)\le kl+u\sqrt{k l}\}.
\]
We first show, uniformly for $|u|\le l^{1/4}$, that
\begin{equation}\label{eq:sharpenergy}
 \frac{E_h^\circ(B(u);R)}{W^h}\ll l^{O(1)}
       \left(\exp(b(u))+\exp([b(u)]_+-\eta l)+D^{-1}\right)
\end{equation}
for some $\eta>0$. Use the last assertion of
Proposition~\ref{prop:count}. For a partition $\pi$ the
factor to restore after \eqref{eq:tilt} is bounded by
\[
   \exp\left(\sum_{S\in\pi}t_S\log(t_S)(kl+u\sqrt{k l})\right).
\]
Together with $(DL)^{-(h-|\pi|)}$ this gives $\exp(b(u))$
for one block. The intermediate partitions satisfy the
same strict comparison as in \eqref{eq:strict}, now with
the common upper bound on each $\Omega(n_i)$ substituted
throughout. Singletons are covered by \eqref{eq:single}.
This proves \eqref{eq:sharpenergy}.

For fixed $\eps>0$, the set $B(a+\eps)$ has mass at least
$\alpha W$ for large $X$, by Lemma~\ref{lem:ek}.
Thus the logarithm in \eqref{eq:energy} is at most
$[b(a+\eps)]_++O(\log l)$.

Conversely, any $B$ of mass at least $\alpha W$ contains
a subset of mass $\gg_{\alpha,\eps}W$ on which
$\Omega(n)\ge kl+(a-\eps)\sqrt{k l}$. Keep tuples in this
subset with $J_m\le\log l$ in the notation of
Section~\ref{sec:law}. The discarded mass is $o(W^h)$
by Lemma~\ref{lem:tails}.
Their total product weight $\prod_i R(n_i)$ summed over
tuples is still $\gg_{\alpha,\eps}W^h$. By \eqref{eq:overlap},
\begin{equation}\label{eq:dualenergy}
             \sum_{m\in\cM} c_B(m)\sqrt{R(m)}
                         \gg_{\alpha,\eps} W^h/l^{O(1)},
\end{equation}
where $\cM$ is the set of their products. For these products
$\omega(m)\ge h(kl+(a-\eps)\sqrt{k l})-\log l$. Inserting
$h^{\omega(m)}$ as in \eqref{eq:recip} gives
\[
               \sum_{m\in\cM}R(m)
                          \ll W^h l^{O(1)}\exp(-b(a-\eps)).
\]
Cauchy's inequality in \eqref{eq:dualenergy} gives the lower
bound $b(a-\eps)-O_{\alpha,\eps}(\log l)$ for the logarithm
in \eqref{eq:energy}. The permutation terms give a lower
bound by a constant depending on $\alpha,h$. Taking the
upper and lower limits after division of the error by
$\sqrt l$, then letting $\eps$ decrease to zero, proves
\eqref{eq:energy}.

Finally take any sequence of $X,D$ along which
$z_{k,h}/\sqrt h$ has a limit $z$ in the extended real line.
For any fixed $u<z$, $b(u)\le-c_u\sqrt l$ eventually, and
$D$ grows at least as a fixed positive power of $L$.
By \eqref{eq:sharpenergy}, $B(u)$ has negligible contribution
from nonpermutations. For any fixed $u>z$, \eqref{eq:energy}
excludes sets of mass at least $\Phi(u)W$ with bounded
normalized energy. These inequalities give the upper bound
and \eqref{eq:mass} by taking $u$ to the limit from below,
using the empty set if $z=-\infty$.
For a uniform choice one may maximize the mass subject to
$E_h^\circ(B;R)\le W^h/l$ for each $X,D$. The sets just
constructed satisfy this stronger condition for every
fixed $u<z$, and the subsequence argument gives
\eqref{eq:mass} for the maximizing sets.
\end{proof}

For $P(T)=T$ this is Theorem~\ref{th:density}. In particular
for $h=2$ and $D=L^{2\log 2-1+o(1)}$ the answer depends on
the size of $\log D-(2\log2-1)l$ compared with $\sqrt l$.
Replacing $D$ by a larger fixed power of $L$ loses this
dependence.

\section{Primitive characters on a short interval}\label{sec:characters}

Let $\Sigma$ be a multiplicative function satisfying
\[
    1\le\Sigma(p^a)=\Sigma(p)\le1+C_0/p
                           \qquad(p\ {\rm prime},\ a\ge1)
\]
for a fixed constant $C_0$. Write $W_\Sigma=\sum_{n\in I}R(n)\Sigma(n)$.
We continue to use \eqref{eq:range}. For $0<\beta<1$
suppose that
\begin{equation}\label{eq:shorter}
  \liminf_{X\to\infty}
     \frac{\log D-(2k\log 2-1)l}{2(\log 2)\sqrt{k l}}
                                      >\Phi^{-1}(1-\beta).
\end{equation}

\begin{thm}\label{th:detect}
For coefficients $a_n$ supported on $I$ with
$|a_n|\le \sqrt{R(n)}\,\Sigma(n)$ suppose
\begin{equation}\label{eq:size}
                \sum_{n\in I}|a_n|\sqrt{R(n)}\ge\beta W_\Sigma.
\end{equation} Let $\sqrt{XH}\le Q\le X^2$.
There exists $c>0$ depending only on the fixed data, $\beta$
and the margin in \eqref{eq:shorter} such that for at least $c Q$ integers $Q<q\le2Q$
one has
\begin{equation}\label{eq:positive}
 \#\left\{\chi\bmod q\text{ primitive}:
            \left|\sum_{n\in I}a_n\chi(n)\right|\ge c\sqrt W\right\}
                                   \ge c\varphi(q),\qquad
                   \varphi(q)\ge c q .
\end{equation}
Conversely, \eqref{eq:positive} at even one such modulus
implies \eqref{eq:size} for some $\beta>0$ depending only
on $c$ and the fixed data.
\end{thm}

For $R=\Sigma=1$ the input condition is a lower bound for
the mean absolute value. The conclusion forces large sums
on a positive proportion of the primitive characters in a
modulus range starting at $\sqrt{XH}$. The length condition
\eqref{eq:shorter} enters through the fourth moment of a
dual sequence. Theorem~\ref{th:energy} identifies a threshold
for that majorant without cancellation of signs. It does
not assert that \eqref{eq:positive} fails for longer intervals.

\begin{proof}
For each fixed $j=1,2,3$ we have
$\sum_{n\in I} R(n)\Sigma(n)^j\ll W$ by
\eqref{eq:mertens}, \eqref{eq:shiu} and Lemma~\ref{lem:ek}.
In particular $\sum |a_n|^2\ll W$ and $W_\Sigma\asymp W$.
Choose $u$ strictly between the right side and the lower
limit in \eqref{eq:shorter}. For $B=B(u)$ defined in
Section~\ref{sec:density}, \eqref{eq:sharpenergy} gives
$E_2(B;R)\ll W^2$. Also
\[
      \sum_{n\in I\setminus B}R(n)\Sigma(n)
                         =(1-\Phi(u)+o(1)) W_\Sigma.
\]
Indeed Lemma~\ref{lem:ek} holds also with $R\Sigma$ in
place of $R$. In \eqref{eq:zeta} the change in each
first order prime coefficient is $O(1/p)$, so absolute
convergence of the new $G$ is unchanged. The proof of
\eqref{eq:beta} and the remaining estimates carry over
since the new prime weights are bounded and
\eqref{eq:mertens} still holds. Define
\[
     b_n=\ind_B(n)\sqrt{R(n)}\frac{a_n}{|a_n|},
       \qquad A(\chi)=\sum_{n\in I}a_n\chi(n),\qquad
               G(\chi)=\sum_{n\in I}b_n\chi(n),
\]
with value zero in the first definition if $a_n=0$.
Since $1-\Phi(u)<\beta$, there is a fixed $\beta_0>0$
such that
\begin{equation}\label{eq:pairing}
 \sum a_n\ov{b_n}\ge \beta_0 W,\qquad
 \sum_m\left|\sum_{nn'=m}b_n b_{n'}\right|^2\ll W^2.
\end{equation}

\subsect{Removing characters of smaller conductor}
For a sufficiently small fixed $\delta>0$ take
\[
 \cQ=\left\{Q<q\le2Q:
          \sum_{p\mid q}1/p\le\delta,\quad\omega(q)\le l^2\right\}.
\]
We have $|\cQ|\gg_\delta Q$. Indeed, for large fixed $z$ the
proportion avoiding all primes up to $z$ is $\gg1/\log z$.
The mean of the sum of $1/p$ for prime divisors $p>z$ is
$O(1/z)+o(1)$ and the mean of $\omega(q)$ is $O(l)$.
Take $z$ large in terms of $\delta$, then apply Markov's
inequality. For these $q$, $\varphi(q)\asymp Q$.

Let $\E_q$ denote the average over all characters modulo
$q$ and $\E_q^*$ the sum restricted to primitive characters
with denominator still $\varphi(q)$. Since $q>H$ we have
\[
  \E_q|A|^2\le\sum|a_n|^2,\qquad
  \E_q A\ov G=\sum_{\substack{n\in I\\(n,q)=1}}a_n\ov{b_n}.
\]
Although $q$ may be less than $X$, different indices
remain distinct modulo $q$. The loss from the coprimality
condition is $O(\delta W)+o(W)$. Indeed, for $p\le\sqrt X$
use \eqref{eq:divisor} with $R\Sigma$ in place of $R$
to bound the loss by $O(W/p)$ per prime. Larger primes
cost $O_\eps(l^2 X^\eps(H/\sqrt X+1))=o(W)$ in all.

Every imprimitive character is induced from a character
modulo $q/p$ for some $p\mid q$. For this $p$, first
restrict $b_n$ to $(n,q)=1$. Orthogonality modulo $q/p$
bounds the contribution to $\E_q|G|^2$ by
\[
       \frac{\varphi(q/p)}{\varphi(q)}
          (1+Hp/q)\sum |b_n|^2
                     \ll (1/p+H/q) W,
\]
since each class contains at most $1+Hp/q$ indices. Hence
$\E_q\ind_{\rm imprimitive}|G|^2\ll(\delta+l^2/\sqrt D)W$.
Taking $\delta$ small and applying Cauchy's inequality, we obtain
\begin{equation}\label{eq:primitive}
              |\E_q^* A\ov G|\ge\beta_0 W/2
                                   \qquad(q\in\cQ)
\end{equation}
for all sufficiently large $X$.

\subsect{The product interval}
Apply the multiplicative large sieve
\cite[pp.~169--195]{IK} to the square of $G(\chi)$.
For coefficients $c_n$ in any interval of length $T$,
the sum of $|\sum c_n\chi(n)|^2$ over primitive characters
of moduli up to $2Q$ is $\ll (T+Q^2)\sum|c_n|^2$.
Indeed, expand by primitive Gauss sums, extend the
character square sum at each modulus to all characters
after expansion, and use orthogonality. The resulting
frequencies are reduced fractions spaced by at least
$1/(4Q^2)$, so the additive large sieve \cite{MV} applies. Its coefficients are supported
in $(X^2,(X+H)^2]$, of length at most $3XH$. With
\eqref{eq:pairing} this gives
\[
    \frac1{|\cQ|}\sum_{q\in\cQ}\E_q^* |G|^4
         \ll\frac{Q^2+XH}{Q^2} W^2\ll W^2 .
\]
Thus $\E_q^* |G|^4\ll W^2$ for at least half the moduli
in $\cQ$. For any such modulus the contribution to
\eqref{eq:primitive} from $|A|<c\sqrt W$ is $O(cW)$.
A set of $\theta\varphi(q)$ primitive characters contributes
at most
\[
        (\E_q|A|^2)^{1/2}(\E_q^*|G|^4)^{1/4}\theta^{1/4}
                       \ll W\theta^{1/4}.
\]
Taking $c$ sufficiently small proves \eqref{eq:positive}.

Conversely, \eqref{eq:positive} implies
$c^3 W\le\E_q|A|^2\le\sum|a_n|^2$, and
\[
  \sum |a_n|^2\le\sum |a_n|\sqrt{R(n)}\,\Sigma(n)
   \le \left(\sum |a_n|\sqrt{R(n)}
                \sum R(n)\Sigma(n)^3\right)^{1/2}.
\]
This proves \eqref{eq:size}.
\end{proof}

\subsect{A small change at each modulus}
In \eqref{eq:positive} we may use coefficients $a_n(q)$
satisfying the same pointwise majorant if
\begin{equation}\label{eq:smallchange}
     \sup_{Q<q\le2Q}\sum_{n\in I}\sqrt{R(n)}
                          |a_n(q)-a_n|=o(W).
\end{equation}
Indeed, use the same $b_n$ for every $q$. The pairing changes
by $o(W)$ and the bound on $\E_q|A|^2$ still holds. The
large sieve only acts on $b_n$. For the converse use the
same proof at one modulus followed by \eqref{eq:smallchange}.

\section{A test on quotients of polynomial values}\label{sec:polynomials}

Suppose now that $P$ has positive leading coefficient.
For positive integers put $\lambda(n)=(-1)^{\Omega(n)}$ and
$\mu(n)=\lambda(n)\ind_{\Omega(n)=\omega(n)}$.
We ask whether
\begin{equation}\label{eq:target}
                   \sum_{n\le x} g(P(n))=o(x)
                           \qquad(g=\lambda\ \text{or}\ \mu),
\end{equation}
ignoring the finitely many nonpositive arguments.
We give a necessary consequence of failure of \eqref{eq:target}.
All the sums to be bounded in this consequence are free of
both signs.

\subsect{Removing large primes}
Fix $0<\eta<1/10$ and
$0<a<\alpha<\min(\eta,1/(20b))$. For $N<n\le2N$ put
$L_N=\log N$. For a positive integer $r$ and $\sigma>0$
consider the factorizations
\begin{equation}\label{eq:line}
 \begin{gathered}
 P(n)=d m,\qquad d=p_1\cdots p_r,\qquad
 p_1\ge\cdots\ge p_r>N^\sigma,\qquad
                  p_r^a<m<p_r^\alpha ,
 \end{gathered}
\end{equation}
with the $p_i$ prime. Let $\cR_r$ denote the resulting
set of triples $(n,d,m)$. Impose strict inequalities between
successive primes when testing the M\"obius sum. In either
case there is at most one such list for a given $n$, since
every prime factor of $m$ is smaller than $p_r$.

\subsect{One prime or two}
Fix smooth probability densities $f_1,f_2$ compactly supported
in $(1.05,1.15)$ and $(1.30,1.40)$ respectively.
For $f=f_1,f_2,f_1*f_2$, with additive convolution, let
$\Pp_{f,U}$ be the law on primes with masses proportional to
\[
               \frac{\rho(p)\log p}{p U} f(\log p/U).
\]
The three normalizing sums tend to $k$ by \eqref{eq:mertens}.
Take
\begin{equation}\label{eq:signed}
  \epsilon_U=\Pp_{f_1*f_2,U}
       -\operatorname{Law}(p p'),\qquad
             a_U(v)=v\,\epsilon_U(v)/\rho(v)
\end{equation}
where $p,p'$ are independent with the respective laws
$\Pp_{f_1,U},\Pp_{f_2,U}$. Define $a_U(v)=0$ off the
support. Then $a_U(v)\ll1$ and
$e^{2.35 U}<v<e^{2.55 U}$ on the support. We take
$U=10^{-j}L_N$ for an integer $j$.

\subsect{The quotient intervals}
Choose constants $C_1>C_2>0$ with
$C_2N^b\le P(n)\le C_1N^b$ throughout the interval for
large $N$. Put $c_*=C_2/(8C_1)$.
Group the terms with $v\mid m$ and $a_U(v)\ne0$ by
\begin{equation}\label{eq:dyad}
   Y\le d<2Y,\qquad Z\le v<2Z,\qquad
   M=\left\lceil C_1 N^b/(Y Z)\right\rceil,\qquad s=m/v ,
\end{equation}
where $Y,Z$ are powers of two. For $j$ large enough depending
on $\sigma,a,\eta$, every nonempty pair has
\[
      c_* M<s\le M,\qquad N^{a\sigma/2}<M<N^{1/10}.
\]
Indeed $m>N^{a\sigma}$ and $m<p_r^\alpha\ll N^{b\alpha}$.
Define
\begin{equation}\label{eq:J}
  J=\left\lceil(\log M)^{2k\log 2-1}
            \exp\big((\log\log M)^{2/3}\big)\right\rceil,\quad
  H=\frac{(1-c_*)M}{J},\qquad Q=\sqrt{M H}.
\end{equation}
Partition $(c_*M,M]$ into $J$ intervals $I=(X,X+H]$.
For the pair $Y,Z$ let $\cT_I$ consist of $(n,d,m)\in\cR_r$
and $v\mid m$ satisfying \eqref{eq:dyad} with $s=m/v\in I$.
For $Q<q\le2Q$ consider the sum
\begin{equation}\label{eq:charsum}
  T_I(\chi)=
    \sum_{(n,d,m,v)\in\cT_I}
        \frac{a_U(v)}{\sqrt{R(s)}}\,\chi(P(n))\,\ov{\chi(dv)}
                                          \qquad(\chi\bmod q).
\end{equation}
Here $R(s)>0$ on every term. The expression in characters
equals $\chi(s)$ if $(dv,q)=1$ and vanishes otherwise.
The range of moduli satisfies
\[
                   v<q^\eta,\qquad q<p_r^\eta
\]
for all sufficiently large fixed $j$, because
$M\ll m<p_r^\alpha$, $\alpha<\eta$, and $M>N^{a\sigma/2}$.
Thus $d$ is automatically coprime to $q$.

\begin{thm}\label{th:poly}
If \eqref{eq:target} fails, there is a sequence $N\to\infty$
along which the following holds for every sufficiently large
fixed rank $r$. There exist $\sigma>0$ and $c>0$ depending
on the rank and the fixed data such that for every sufficiently
large fixed $j$, and $N$ sufficiently large on the sequence
in terms of $r,j$, one has all of the following.
\begin{itemize}
\item There are at least $c L_N U$ pairs $Y,Z$ as in
\eqref{eq:dyad}, each with at least $c J$ intervals $I$
as in \eqref{eq:J} for which the next assertion holds.
\item For at least $c Q$ integers $Q<q\le2Q$, at least
$c q$ primitive characters modulo $q$ satisfy
\begin{equation}\label{eq:needed}
       |T_I(\chi)|\ge c\frac{N}{L_N U\sqrt{M J L_N^{k-1}}}.
\end{equation}
\end{itemize}
For every pair, interval and modulus under consideration,
even without a bias, the root mean square over all characters
is at most a constant times the scale in \eqref{eq:needed}.
\end{thm}

For an irreducible polynomial $J=(\log M)^{2\log 2-1+o(1)}$.
For $P(n)=n^2+1$ the right side of \eqref{eq:needed} is
comparable to $\sqrt{Y Z}/(L_N U\sqrt J)$ up to fixed
constants. In particular it exceeds $\sqrt{Y}N^{10^{-j}}$
for every sufficiently large $N$ at fixed $j$.
The theorem gives a sufficient target for a proof of
\eqref{eq:target}. For example, it would suffice to prove,
for every rank and margin and infinitely many fixed $j$,
that outside $o(L_N U)$ pairs and then $o(J)$ intervals
the number of primitive characters exceeding any fixed
positive multiple of the scale in \eqref{eq:needed}, summed
over $Q<q\le2Q$, is $o(Q^2)$.

\subsect{Keeping the bias}
Suppose \eqref{eq:target} fails. By dyadic summation and
passage to a subsequence,
$N^{-1}\sum_{N<n\le2N}g(P(n))\to\beta\ne0$.
Let $S_r^0$ be the sum of $g(m)$ over \eqref{eq:line}
without the lower bound on $p_r$. By diagonal extraction
we can suppose that $(-1)^r S_r^0/N\to\beta_r$ for every
fixed $r$. We use the small cofactor theorem
\cite[Theorem~1.1]{Cofactor}. For any finite set $\cR$ of
ranks with $w|\cR|\ge1$, where $w=\alpha^k-a^k$, it gives
\[
  \left|\beta-\frac{1}{c_k w|\cR|}
                       \sum_{r\in\cR}\beta_r\right|
                 \ll_P (w|\cR|)^{-1/2},\qquad
                   c_k=e^{-k\gamma}/k!
\]
with $\gamma$ Euler's constant. The same constant in the
bound applies to every such finite set after taking the
limit. It follows that $\beta_r\to c_k w\beta$ as
$r\to\infty$. Otherwise we could choose arbitrarily large
finite sets on which the errors all have the same sign
and are bounded away from zero.

For every fixed sufficiently large $r$ the lower bound on
$p_r$ can now be inserted with a sufficiently small fixed
$\sigma>0$. Indeed the number of distinct primes in
$(N^\sigma,N^{1/4}]$ dividing $P(n)$ has mean
$k\log(1/(4\sigma))+O_P(1)$ and variance at most the mean
plus $o(1)$. This follows by \eqref{eq:mertens} and counting
roots for single primes and pairs of primes by the Chinese
remainder theorem, with total error $O_P(N^{-1/2})$ for
pairs. By Chebyshev's inequality the proportion with fewer
than $r$ such primes can be made arbitrarily small. Since
the list in \eqref{eq:line} consists of the largest $r$
prime factors, counted with multiplicity, we have
\begin{equation}\label{eq:bias}
             |S_r|=\left|\sum_{(n,d,m)\in\cR_r}g(m)\right|
                                                        \gg N .
\end{equation}
We fix $\sigma$ for each of these ranks.

\subsect{Inserting a small factor}
For $j\ge j_0$ with $U=10^{-j}L_N\ge L_N^{9/10}$ write
$Z_j(n)=\sum_{v\mid P(n)}|a_U(v)|$. For $j_0$ sufficiently
large and all $|F(n)|\le1$,
\begin{equation}\label{eq:bessel}
   \sum_j\left|\frac1N\sum_{N<n\le2N}
                        F(n)(Z_j(n)-2)\right|^2\ll1 .
\end{equation}
To check this, the density of $u\mid P(n)$ in the interval
is $\rho(u)/u+O(\rho(u)/N)$. The main term for the mean of
$Z_j$ is exactly 2, by the two disjoint probability laws
in \eqref{eq:signed}. Distinct indices use disjoint primes,
giving main term 4 for the mean of $Z_j Z_{j'}$ when
$j\ne j'$. The diagonal means are bounded by expanding the
two divisors. There are at most four distinct primes and
$\sum_{\exp U<p<\exp(3U)}\rho(p)/p\ll1$ by
\eqref{eq:mertens}. All errors per pair of indices are
$O_P(N^{-1/2})$ if $12\cdot 10^{-j_0}<1/2$. Thus the Gram
matrix of the $Z_j-2$ with the normalized counting measure
has bounded absolute row sums, proving \eqref{eq:bessel}.

Take $F(n)=g(m)$ on \eqref{eq:line}, zero elsewhere. For
large enough $j_0$ all inserted primes are less than $p_r$,
so $v\mid P(n)$ is equivalent to $v\mid m$ on our support.
Put
\[
  S_{r,j}=\sum_{\substack{(n,d,m)\in\cR_r\\v\mid m}}
                           a_U(v)g(m/v).
\]
For Liouville, $a_U(v)g(m/v)=-|a_U(v)|g(m)$.
The identity holds for M\"obius unless an inserted prime
has its square in $P(n)$. The number of such $n$ is
$\ll\sum_{\exp U<p<\exp(3U)}(1+N/p^2)$, with $O_P(L_N^2)$
possible divisors $v$ per $n$. Thus in both cases
\[
  S_{r,j}=-\sum_{N<n\le2N}F(n)Z_j(n)
       +O_P\big(L_N^2(\exp(3U)+N\exp(-U))\big).
\]
After a further diagonal extraction all $S_r/N$ and
$S_{r,j}/N$ converge for fixed indices. By
\eqref{eq:bessel} the limits of $(S_{r,j}+2 S_r)/N$
are square summable in $j$, by first considering finite
sets. With \eqref{eq:bias} this gives
\begin{equation}\label{eq:insert}
                     |S_{r,j}|\gg N
\end{equation}
for every sufficiently large fixed $j$, with a constant
independent of $j$.

\subsect{An upper bound for a single quotient}
Fix $Y,Z$ and write $t_s$ for the sum of $a_U(v)$ over
\eqref{eq:line} and \eqref{eq:dyad} with $v\mid m$ and
$m/v=s$. Put
\[
    X_0=\frac{N}{L_N U},\qquad V=M L_N^{k-1},\qquad
    \Sigma(s)=\prod_{\substack{p\mid s\\p>2b}}
                         (1-\rho(p)/p)^{-1},
\]
omitting also the finitely many primes dividing the
integer $c$ used in the proof of \eqref{eq:weightfacts}.
This is an admissible $\Sigma$ for
Theorem~\ref{th:detect}. We claim that even with absolute
values inside the sum,
\begin{equation}\label{eq:quotient}
                  |t_s|\ll\frac{X_0}{V}R(s)\Sigma(s).
\end{equation}

Fix $s,v$. In each of the $\rho(sv)$ root classes the
variable $n$ runs over a progression of length
$\asymp N/(sv)\gg N^{9/10}$. For a prime $p\le N^\delta$
with $\delta<\sigma$, $p\nmid sv$, and subject to the same
fixed exclusions as in $\Sigma$, we must avoid all $\rho(p)$
roots of $P$. Indeed $P(n)/(sv)=d$ has no prime divisor
below $N^\sigma$. The Selberg upper bound sieve
\cite[pp.~153--167]{IK} bounds the number for each root class by
\[
 \ll \frac{N}{sv}\prod_{p\le N^\delta}^{\prime}
                   (1-\rho(p)/p)+N^{1/4+o(1)}
             \ll\frac{N\Sigma(sv)}{sv L_N^k},
\]
with the prime on the product denoting the stated exclusions.
For detail, use sieve weights supported up to $N^{1/8}$.
In the full sum over squarefree products of sieving primes,
with local weights $\rho(p)/(p-\rho(p))$, the expected
logarithm of the product after normalization is at most
$k\delta L_N+O_P(1)$ by \eqref{eq:mertens}. Hence truncation
keeps a fixed proportion if $\delta$ is small enough.
The remainder for a pair of divisors $d_1,d_2$ in the
squared weights is at most $O(b^{\omega([d_1,d_2])})$
before multiplying by weights of size $N^{o(1)}$.
This gives the stated error.

Now $\rho(sv)\le R(s)\rho(v)$ for large $N$ since the
primes of $v$ are away from the finite exceptional set.
Also $\Sigma(sv)\ll\Sigma(s)$. Finally
\[
        \sum_{Z\le v<2Z}\rho(v)|a_U(v)|/v
             =\sum_{Z\le v<2Z}|\epsilon_U(v)|\ll 1/U.
\]
For a single prime this follows from the mass $O(1/p)$
and the prime number theorem on a dyadic interval.
For the product, fix one prime and apply this bound to
the other before averaging over the first. Since
$s>c_*M$, this proves \eqref{eq:quotient}.

\subsect{Applying the character theorem}
By \eqref{eq:shiu} we have
\[
     \sum_{s\in I}|t_s|\ll X_0/J,\qquad
        \sum_{c_*M<s\le M}|t_s|\ll X_0 .
\]
There are $O(L_N U)$ pairs $Y,Z$. Thus \eqref{eq:insert}
gives $\gg L_N U$ pairs, each with $\gg J$ intervals
satisfying $|\sum_{s\in I}t_s g(s)|\gg X_0/J$.
All the implied constants may depend on the rank and the
fixed data, and are uniform for the indicated $j$.

For such an interval use Theorem~\ref{th:detect} with
\[
     a_s=\frac{V}{C_3 X_0}\frac{t_s}{\sqrt{R(s)}},
\]
where $C_3$ is a sufficiently large constant. Set $a_s=0$
when $R(s)=0$. We have $W\asymp V/J$,
$X/H\asymp J$, $\log X\asymp L_N$, and \eqref{eq:J}
ensures \eqref{eq:shorter}. Formula \eqref{eq:quotient}
gives the pointwise bound, and the large interval sum
gives \eqref{eq:size}.

To enforce $(v,q)=1$, discard from $t_s$ the terms where
a prime of $v$ divides $q$. The total absolute change in
$t_s$ summed over $s$ is at most
\[
        \ll L_N^2\sum_{\substack{p\mid q\\p>\exp U}}(1+N/p)
          \ll L_N^3(1+N\exp(-U))=o(X_0/J).
\]
This proves \eqref{eq:smallchange} after rescaling, and
\eqref{eq:quotient} still holds for the restricted sum.
Theorem~\ref{th:detect} now proves \eqref{eq:needed}
since $(X_0/V)\sqrt W\asymp X_0/\sqrt{VJ}$.
The same upper scale for the root mean square on all
intervals follows by orthogonality using $q>H$.
This proves Theorem~\ref{th:poly}.

The proof also describes the strength of the proposed test.
For an individual quotient interval, a lower bound
$\sum_{s\in I}|t_s|\gg X_0/J$ suffices for the character
conclusion and follows from it, by the converse in
Theorem~\ref{th:detect}. Excluding these large character
values would therefore give cancellation even against
arbitrary bounded coefficients on $s$. The original question
\eqref{eq:target} requires cancellation against two specific
signs. This difference remains relevant when choosing what
to estimate.

\subsect{Assistance and verification}
OpenAI Codex (GPT-6) provided substantial assistance with
the research, proofs, writing, literature searches and
internal checks. These are proposed proofs. No part is
claimed to have been verified and understood by a human.

The file \texttt{multiplicities\_checks.js} tests the opening
example, matrix and overlap bounds, weighted energy identities
and the forest calculation for small graphs. The checks include
all bipartite graphs on two sets of four vertices, and all
assignments of four levels to the cells of a three by three
matrix. They do not verify the asymptotic estimates.

\Needspace{10\baselineskip}
\begingroup
\fontsize{10pt}{12.4pt}\selectfont

\endgroup

\end{document}